\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}\pdfgentounicode=1
\fi
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,array,microtype}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Sparse quadratic compression from bounded min-plus observations},
 pdfauthor={Robert Barritz},pdfsubject={Preprint; Version 3; 28 October 2026; candidate results; novelty unresolved},
 pdfkeywords={Boolean costs, min-plus observations, quadratic representation, response cap}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newcommand{\B}{\{0,1\}^3}
\newcommand{\HH}{\mathcal H_L}
\newcommand{\peak}{\operatorname{peak}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\supp}{\operatorname{supp}}
\allowdisplaybreaks
\PaperTitle{Sparse quadratic compression from bounded min-plus observations}
\PaperAuthors{Robert Barritz}
\PaperAffiliation{Independent Researcher}
\PaperPublicVersion{3}
\PaperEditionDate{28 October 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
A finite nonnegative cost on three Boolean variables is observed by adding
unary penalties on at most two coordinates and taking a minimum. We seek a
replacement that preserves these absolute observations, uses no hidden
variables, and is a sum of nonnegative unary and pair tables. For bounded
integer penalty strengths, twelve measurements determine the observation
profile. We give an explicit procedure for the least possible peak response
at each budget of zero, one, two or three genuine pair scopes. The two-pair
case reduces to at most twelve tables; the three-pair case to at most fifteen
supports and a cube transportation problem. The construction preserves a
common coefficient grid, with an explicit rounding rule in the three-pair
case. Examples distinguish observation matching from full-response and
full-min-marginal matching. For nonnegative Boolean pair-network sources
with peak $M>0$, full-margin replacements have optimal peak strictly below
$3M$, although the uniform factor three is a nonattained supremum; an effective source grid
of spacing $h$ gives the sharp bound $3M-h$. The proofs specialize classical
residuation, covering, flow and majority-preservation arguments.
\end{abstract}
\PaperAssuranceStatus{The principal results are candidates under AIM-R v2.6
Accepted~\cite{AIMR}. The established-status verification threshold has not
been met: the general completeness arguments are not mechanically verified,
and no qualified human examination is documented. The cap results use the
stated proper-context and baseline hypotheses; grid attainment is proved when
both observations and context cells lie on the common grid. The separate
network-source grid bound assumes effective response values on the grid.
Historical novelty remains unresolved.}

\section{The replacement problem}
Let $B=\B$ and let $F:B\to\mathbb R_{\ge0}$ be finite.
An observation consists of a context $H:B\to\mathbb R$ and the number
\begin{equation}\label{eq:obs}
 o_H=\min_{b\in B}\{F(b)+H(b)\}.
\end{equation}
Constants matter: equality of observations is not equality modulo an
additive constant. Fix an integer $L\ge1$. Our observation menu $\HH$
contains $H=0$ and every penalty
\begin{equation}\label{eq:menu}
 H(b)=\sum_{i\in I}\lambda_i\mathbf1[b_i\ne u_i],\qquad
 1\le |I|\le2,\quad u\in\{0,1\}^I,\quad
 \lambda_i\in\{1,\ldots,L\}.
\end{equation}
Thus the menu has $1+6L+12L^2$ contexts. A context is \emph{proper} if it
omits at least one coordinate. All contexts in this menu are proper.

A permitted replacement has no hidden variables and has the form
\begin{equation}\label{eq:rep}
 Q(b)=c+\sum_i u_i(b_i)+\sum_{i<j}\phi_{ij}(b_i,b_j),
 \qquad c,u_i,\phi_{ij}\ge0,
\end{equation}
with finite table entries. It must give exactly the numbers
\eqref{eq:obs} for every $H\in\HH$. Repeated tables on a pair are first
aggregated. A pair scope $ij$ is \emph{genuine} when
\[
 J_{ij}=\phi_{ij}(0,0)+\phi_{ij}(1,1)
             -\phi_{ij}(0,1)-\phi_{ij}(1,0)\ne0.
\]
A nonnegative table with $J_{ij}=0$ can be split into nonnegative unary
tables by the row--column construction in Theorem~\ref{thm:path}, so it
need not be counted. Constants and unaries are uncharged in
this scope count. They must still be nonnegative. Equivalently, the genuine
scopes are the nonzero quadratic coefficients of $Q$.

Write $\peak(Q)=\max_b Q(b)$. For $p=0,1,2,3$, let $C_p$ be the infimum
of $\peak(Q)$ over matching replacements with at most $p$ genuine scopes;
an empty feasible set gives $C_p=+\infty$. We will show that every finite
$C_p$ is attained and compute all four values. Given a finite real response
cap $C$, the desired answer is the smallest $p$ with $C_p\le C$.
Without a response cap, it is the smallest $p$ with $C_p<+\infty$.
The cap bounds the response table, not the sum of factor entries or a
coefficient norm. On three boundary vertices, ordinary treewidth at most
two is automatic.

The general procedure allows an arbitrary nonnegative source $F$, with no
network realization assumed; the supplied observations are promised to be
consistent with some such $F$. Section~\ref{sec:sharp-cap} adds a conditional
sharp-cap guarantee when the source comes from a nonnegative Boolean pair network.
For rational data the procedure uses exact rational arithmetic; comparisons
with a numerical tolerance would define a different problem.

\paragraph{A running example.}
For $L=1$ take $F(b)=\min(1,b_1+b_2+b_3)$, the Boolean OR cost.
In lexicographic order $000,001,\ldots,111$ its table is
$(0,1,1,1,1,1,1,1)$. We will obtain
\begin{equation}\label{eq:or-summary}
 (C_0,C_1,C_2,C_3)=(\infty,\infty,2,4/3).
\end{equation}
Thus a third pair scope can lower the peak even when all observations
already have a two-pair replacement. Integer factor entries change the
three-pair threshold to $2$. Section~\ref{sec:examples} gives the tables
and explains these values.

\paragraph{Context and contribution.}
The least compatible table and its tight-witness condition below are
classical min-plus residuation and covering; their precise max-plus
antecedent is Butkovi\v c~\cite[Section~2, Theorem~2.1 and
Corollary~2.1]{Butkovic}. Nonnegative pair realization will be a small
transportation problem, using the weighted Hall condition and integral
flow~\cite{Hall,FordFulkerson}. We give the specializations and completeness
arguments explicitly, rather than invoke a general optimization solver.
The purpose is a constructive account of the four cap thresholds and the
distinctions between the observation models. We make no claim to a new
general residuation, factorization or flow method, or to historical priority
for the precise specialized formulas.

This task also differs from exact compression of all eight response values
by a network with hidden variables, as in~\cite{BarritzRT}. Here only the
specified observations must agree, the replacement has no hidden variables,
and its peak is optimized. The proofs below do not depend on a universal
network compression theorem.

Minima over row supports also occur in the tropical iterative
proportional-scaling method of Boniface, Devriendt and Ho\c{s}ten
\cite[Section~6]{BDH}. Their tropical affine-space results
\cite[Theorem~4 and Proposition~5]{BDH} are related marginal-completion
machinery. For rational floor data, specializing those results gives a
one-cell completion, after normalization and the witness and transportation
steps used here; the support explains this derivation. It does not by itself
optimize the distribution of the parity deficit. We give direct cube proofs;
priority of the cap formulas remains unresolved.

\paragraph{Mechanism.}
The observations first give a least compatible table. A matching response
must dominate it while leaving a tight minimizer unchanged for every
context. Because a proper context omits a coordinate, each floor vertex
has a neighbour of at least equal value. This property makes a one-cell
correction on each path face safe under a feasible cap. It also supplies
the antipodal headroom needed for nonnegative cube transportation. The
resulting finite certificates are at most twelve balanced path tables or
fifteen parity supports, with explicit factors after a capacity allocation.

\section{Twelve observations and the compatible floor}\label{sec:floor}
For a pair $I=\{i,j\}$ and $u\in\{0,1\}^I$, define the anchor
\begin{equation}\label{eq:anchor}
 e_I(u)=\min_b\{F(b)+L d_H(b_I,u)\},
\end{equation}
where $d_H$ is Hamming distance. These are twelve permitted observations.
Set
\[
 e_i(s)=\min_t e_{ij}(s,t),\qquad
 m=\min_{s,t}e_{ij}(s,t).
\]
Consistency makes these definitions independent of the other coordinate;
in particular $m=\min F=o_0$.

\begin{proposition}[Observation reduction]\label{prop:anchors}
If $H\in\HH$ is regarded as a function on a pair $I$ containing its
support, then
\begin{equation}\label{eq:envelope}
 o_H=\min_{u\in\{0,1\}^I}\{e_I(u)+H(u)\}.
\end{equation}
The twelve anchors determine the whole observation profile, including
$o_0$, but need not determine $F$.
\end{proposition}
\begin{proof}
Every such $H$ is $L$-Lipschitz for Hamming distance. For each $t$,
$\min_u\{L d_H(t,u)+H(u)\}=H(t)$: the Lipschitz inequality gives
the lower bound, and $u=t$ gives equality. Substitute \eqref{eq:anchor}
and exchange the two finite minima. Taking $H=0$ gives the baseline.
The same identity applies to any proposed replacement, so matching the
anchors is sufficient as well as necessary.
\end{proof}

For a finite context family $\mathcal H$, matching means matching all its
observations, and $C_p(\mathcal H)$ denotes the same peak infimum for that
family. We omit the argument when the family is fixed; the initial notation
was $C_p=C_p(\mathcal H_L)$. Now allow any finite consistent proper-context
family $\mathcal H$ containing $0$. Define
\begin{equation}\label{eq:floor}
 a_b=\max_{H\in\mathcal H}\{o_H-H(b)\},\qquad
 S_H=\{b:a_b+H(b)=o_H\},\qquad T=\max_b a_b.
\end{equation}
We call $a$ the \emph{compatible floor}; a state in $S_H$ is a tight
witness for that context. For the bounded menu,
\begin{equation}\label{eq:flooranchors}
 a_b=\max_{i<j}e_{ij}(b_i,b_j).
\end{equation}
Indeed, Lipschitz continuity gives $o_H-H(b)\le e_I(b_I)$, while the
anchor favouring $b_I$ attains the corresponding term of the maximum.
Singleton and baseline terms are dominated by pair terms. Consequently
the family consisting of the twelve anchors and $H=0$ gives the same
floor and matching problem as $\HH$. We use that smaller family in the
algorithm; it involves no thirteenth measurement.

\begin{lemma}[Floor, witnesses and neighbours]\label{lem:floor}
The floor satisfies $m\le a\le F$, $\min a=m$, and has all the stated
observations. A table $q$ matches them if and only if $q\ge a$ and each
$S_H$ contains a state with $q_b=a_b$. In particular,
\begin{equation}\label{eq:intermediate}
 a\le r\le q,\quad q\text{ matching}\quad\Longrightarrow\quad
 r\text{ matching}.
\end{equation}
Every cube vertex $v$ has a neighbour $w$ with $a_w\ge a_v$.
\end{lemma}
\begin{proof}
The observation inequalities give $a\le F$ and $a_b+H(b)\ge o_H$.
Taking minima proves that $a$ matches. The baseline gives $a\ge m$;
evaluating at a minimizer of $F$ gives $\min a=m$. A matching $q$ must
dominate every $o_H-H$, hence $a$. If $q_b+H(b)=o_H$, then
$q_b\ge a_b$ and $a_b+H(b)\ge o_H$ force $q_b=a_b$ and $b\in S_H$.
Conversely such an unchanged witness supplies the required minimum.
This also proves \eqref{eq:intermediate}.

For the neighbour assertion choose a context attaining the maximum in
\eqref{eq:floor} at $v$. Flip a coordinate omitted by that context.
Its value is unchanged, so the maximum defining $a_w$ is at least $a_v$.
\end{proof}

For the classical covering correspondence, put
$A_{H,b}=o_H-H(b)$ and $x_b=-q_b$. The equations become
$\max_b(A_{H,b}+x_b)=0$; the principal solution is $\bar x_b=-a_b$.
Preserving a tight column in every row is exactly the witness condition.
This identifies the standard content of Lemma~\ref{lem:floor} without
assigning it separate novelty.

If a complete proposed output vector is not promised consistent, first
form \eqref{eq:floor}, require finite outputs and $o_0\ge0$, and test
$\min_b(a_b+H(b))=o_H$ for every supplied context. Passing makes $a$
itself a nonnegative source. Necessity follows from the preceding proof.
This full-vector consistency test precedes the twelve-anchor shortcut;
we do not assert that arbitrary twelve numbers are consistent.

\section{Zero, one and two pair scopes}\label{sec:path}
We first return to the bounded menu. Say that condition $Z$ holds when
\begin{equation}\label{eq:Z}
 e_{ij}(s,t)=e_i(s)+e_j(t)-m\quad\text{for all pairs and cells}.
\end{equation}
For distinct $i,j,k$, condition $O_k$ requires these identities only on
the two cross pairs $ik$ and $jk$.

\begin{proposition}[Independent blocks]\label{prop:blocks}
If $Z$ holds, then
\begin{equation}\label{eq:C0}
 C_0=m+\sum_i\max_s(e_i(s)-m);
\end{equation}
otherwise $C_0=+\infty$. Moreover,
\begin{equation}\label{eq:C1}
 C_1=\min_{k:O_k}\left\{\max_{s,t}e_{ij}(s,t)
                              +\max_u e_k(u)-m\right\},
 \qquad\{i,j,k\}=\{1,2,3\},
\end{equation}
with an empty minimum equal to $+\infty$.
\end{proposition}
\begin{proof}
The canonical tables are
$q_0=m+\sum_i(e_i-m)$ and $q_k=e_{ij}+e_k-m$.
Their displayed terms can be chosen nonnegative, since all envelopes
are at least $m$. Each pair anchor envelope $e_{ij}$, and hence each singleton envelope
$e_i=\min_t e_{ij}$, is $L$-Lipschitz. Clipping any of these envelopes
again leaves it unchanged by the argument of Proposition~\ref{prop:anchors};
also $\min_t e_{ij}(s,t)=e_i(s)$. Equation~\eqref{eq:envelope} and independent minimization
over the blocks prove matching under $Z$ and $O_k$, respectively.

Conversely a zero-pair response separates into unary blocks, and a
one-pair response can be written $q=f(b_i,b_j)+g(b_k)$. Minima under probes
on different blocks add, with the baseline counted once. This forces the
stated anchor identities. For a block table $f$ define its clipped envelope
$f^L(u)=\min_t\{f(t)+L d_H(t,u)\}$. In the one-pair case,
\begin{equation}\label{eq:blocks}
 e_{ij}=f^L+\min g,\qquad e_k=g^L+\min f,\qquad
 q_k=e_{ij}+e_k-m=f^L+g^L\le f+g=q,
\end{equation}
since $m=\min f+\min g$ and each envelope is pointwise no larger than
its block. Thus the canonical table has the least peak for that
decomposition. Similarly, if $q=c+\sum_i f_i(b_i)$, then
$q_0=c+\sum_i f_i^L\le q$. Taking the displayed peaks proves
\eqref{eq:C0} and \eqref{eq:C1}. If the anchor values lie in
$h\mathbb Z$, the nonnegative canonical block factors do as well.
\end{proof}

For two scopes we use the compatible floor, now for any finite proper
family containing $0$. A graph on three vertices with at most two edges
is contained in a path. Choose its hub $k$, and let $i,j$ be the other
coordinates. For $c=0,1$ calculate the face difference
\begin{equation}\label{eq:dface}
 d_c=a(0,0,c)+a(1,1,c)-a(0,1,c)-a(1,0,c),
\end{equation}
where the argument order is $(i,j,k)$. Form candidates independently on
the two faces: if $d_c>0$, raise either one off-diagonal cell by $d_c$;
if $d_c<0$, raise either one diagonal cell by $-d_c$; if $d_c=0$, make
no change. There are at most four candidates per hub and twelve overall.
Retain only those with the prescribed observations.

\begin{theorem}[Path cap]\label{thm:path}
For a consistent finite proper-context family containing $0$, the least
peak among matching nonnegative replacements with at most two genuine
pair scopes is the minimum peak among the retained candidates. An empty
set gives $+\infty$. Every retained table has explicit nonnegative path
factors. If all outputs and context cells lie in $h\mathbb Z$, $h>0$,
every finite optimum is attained by factors on the same grid.
\end{theorem}
\begin{proof}
The correction balances both faces. A balanced nonnegative $2\times2$
face is additively separable. For a candidate $g$ define
\[
 r(x,c)=\min_y g(x,y,c),\quad s(y,c)=\min_x g(x,y,c),\quad
 t(c)=\min_{x,y}g(x,y,c).
\]
Here $x,y\in\{0,1\}$ are values of coordinates $i,j$.
Then $g(x,y,c)=(r(x,c)-t(c))+s(y,c)$, giving nonnegative tables
on $ik$ and $jk$.
These formulas preserve a common grid.

For completeness let $q$ be a matching path response with peak at most
$C$. It dominates $a$. On a face with nonzero difference, call the floor
values on the required pair $B,E$, and those on the kept pair $A,D$.
The required pair is off-diagonal when $d_c>0$, diagonal when $d_c<0$.
In either orientation $\delta=A+D-B-E=|d_c|>0$.
Write $\Delta_A,\Delta_B,\Delta_D,\Delta_E$ for the increments
of $q-a$ at these four labelled positions. Balance gives
\[
 \Delta_B+\Delta_E-\Delta_A-\Delta_D=\delta.
\]
Thus at least one of $B,E$ has positive increment in $q-a$. Concentrating the whole
correction on one such cell leaves every original unchanged tight
witness intact. We must show that an eligible choice fits the cap.

If only one required cell has positive increment, that increment is at
least $\delta$, so concentration there is bounded pointwise by $q$
on that face. If both have
positive increments, the two proposed new values are $A+D-E$ and
$A+D-B$. Suppose both exceed $C$. Since $A,D\le C$, this implies
\begin{equation}\label{eq:strictAD}
 A,D>\max(B,E)\ge m.
\end{equation}
Each of the $A,D$ vertices has only $B,E$ as in-face neighbours.
Lemma~\ref{lem:floor} therefore forces their parallel neighbours in the
other hub face to have floor values $A'\ge A$ and $D'\ge D$.

Every $q$ value in the first face exceeds $m$: this follows from
\eqref{eq:strictAD} on the kept pair and the positive increments on the
required pair. Since $\min q=m$, a baseline minimizer lies in the other face.
It cannot be at the $A',D'$ positions, whose values exceed $m$, so it
is at one of the two positions parallel to the required pair. Label the four parallel
vertices $v_A,v_B,v_D,v_E$ in the corresponding order. Face additivity
of $q$ gives
\[
 A+D\le A'+D'\le q_{v_A}+q_{v_D}=q_{v_B}+q_{v_E}\le m+C.
\]
Both concentrated values are consequently at most $A+D-m\le C$,
a contradiction. One originally positive cell on each required pair
can therefore receive the whole correction within the cap.

Choose the cells $v_c$ on both nonzero faces from this same fixed $q$,
each with $q_{v_c}>a_{v_c}$, and put
\[
 g=a+\sum_{c:d_c\ne0}|d_c|\mathbf1_{\{v_c\}}.
\]
Zero-difference faces remain at $a$. Then
$\supp(g-a)\subseteq\supp(q-a)$, so every original unchanged tight
witness survives, even if its face's chosen increment exceeds the
original increment at that chosen cell. Lemma~\ref{lem:floor} gives
matching, and the cap-fitting choices give $\peak(g)\le C$.
The reverse implication holds because every retained candidate is itself
a feasible path table. This proves the optimum formula and attainment.
\end{proof}

For the bounded menu, test each candidate on the twelve anchors, or on
those anchors and the inferred baseline. This computes $C_2$.
The two counts of twelve have different meanings: twelve measurements
encode this particular menu; twelve path candidates also apply to other
proper families when their observations are supplied. The latter is not
a twelve-query result for arbitrary families.

\section{The optimal three-pair cap}\label{sec:triangle}
The remaining construction uses the cube graph. A cell of a nonnegative
pair table on $ij$ contributes the same amount at the two vertices
joined in the omitted coordinate direction. Hence pair tables are
nonnegative edge weights whose weighted degrees are the response values.
Unaries and constants can be absorbed into this cone by placing them in
any containing pair table.

\begin{lemma}[Cube transportation]\label{lem:cube}
A table $r:B\to\mathbb R_{\ge0}$ is a sum of nonnegative pair tables
if and only if its even and odd parity totals are equal, say to $S$, and
\begin{equation}\label{eq:hall}
 r_v+r_{\bar v}\le S\quad\text{for every antipodal pair }v,\bar v.
\end{equation}
If $r$ lies on a common grid, the factors can be chosen on that grid.
\end{lemma}
\begin{proof}
The cube is $K_{4,4}$ with its antipodal matching removed; denote its
even and odd sides by $E,O$. The relevant supply--demand criterion is the
weighted form of Hall's condition~\cite{Hall,Gale}. Here is a direct
min-cut derivation. Join a source to each $v\in E$ with capacity $r_v$,
each $w\in O$ to a sink with capacity $r_w$, and each cube edge from
$E$ to $O$ with capacity $S$. A cut crossing a middle edge has capacity
at least $S$. Otherwise its source side consists of the source, some
$X\subseteq E$, and $Y\subseteq O$ with $N(X)\subseteq Y$, and its
capacity is $S-r(X)+r(Y)$, where $r(X)=\sum_{v\in X}r_v$.
Thus every cut has capacity at least $S$ exactly when
$r(X)\le r(N(X))$ for all $X\subseteq E$. Max-flow/min-cut
\cite{FordFulkerson} then supplies a flow of value $S$, saturating
all prescribed degrees.

A singleton $X$ has all odd neighbours except its antipode, giving
\eqref{eq:hall}. Any $X$ of size at least two has all four odd vertices
as neighbours, so its inequality follows from nonnegativity and the
equal totals. These are all the constraints. The flow gives the edge
weights, hence the pair cells. The case $S=0$ is the zero table.
For grid data, every cycle is even because the graph is bipartite.
Remove cycles from a feasible flow by alternating adjustments until its
positive support is a forest. Each adjustment
preserves all degrees and removes an edge without creating a new one.
Leaf elimination in that forest forces each remaining edge weight to
lie in $h\mathbb Z$, proving the grid statement.
\end{proof}

Equal parity totals alone would only remove the cubic coefficient.
They do not suffice for nonnegative factors: the table supported with
value $1$ at $000$ and $111$ has equal totals but violates
\eqref{eq:hall}. We will use the omitted-coordinate property to supply
the missing inequalities.

Choose a deficient parity class $P$, so that
\begin{equation}\label{eq:deficit}
 A_P=\sum_{b\in P}a_b\le A_{P^c}=\sum_{b\notin P}a_b,
 \qquad D=A_{P^c}-A_P\ge0.
\end{equation}
If $D>0$, call a nonempty $U\subseteq P$ admissible when
\begin{equation}\label{eq:admissible}
 S_H\not\subseteq U\quad\text{for every supplied context }H.
\end{equation}
Thus increments confined to $U$ leave some tight witness for each context.

\begin{theorem}[Triangle cap]\label{thm:triangle}
For any consistent finite proper-context family containing $0$, the
least three-pair peak is $C_3=T$ when $D=0$. When $D>0$, it is
\begin{equation}\label{eq:C3}
 C_3=\min_{\substack{\varnothing\ne U\subseteq P\\U\text{ admissible}}}
       \max\left\{T,\frac{D+\sum_{b\in U}a_b}{|U|}\right\}.
\end{equation}
There are at most fifteen supports to test, at least one is admissible,
and the minimum is attained by finite nonnegative pair factors.
\par\smallskip
For the grid version, suppose that all outputs and all context cells
lie in $h\mathbb Z$. The optimum with grid factors is obtained by
replacing the average in \eqref{eq:C3} by
\begin{equation}\label{eq:grid}
 h\ceil{\frac{D+\sum_{b\in U}a_b}{|U|h}}.
\end{equation}
The zero-deficit value remains $T$.
\end{theorem}
\begin{proof}
For $v\in P$, the three neighbours of its antipode are $P\setminus\{v\}$.
Lemma~\ref{lem:floor} and nonnegativity imply
\[
 a_{\bar v}\le\sum_{u\in P\setminus\{v\}}a_u=A_P-a_v.
\]
Thus, with $S=A_{P^c}$, every antipodal pair has headroom
\begin{equation}\label{eq:headroom}
 S-a_v-a_{\bar v}\ge D.
\end{equation}
Any nonnegative increment $x$ supported on $P$ with total $D$ balances
the parity totals, and $x_v\le D$ ensures all inequalities
\eqref{eq:hall}. Lemma~\ref{lem:cube} realizes $a+x$ by nonnegative
pairs. If $D=0$ this proves that $a$ itself is feasible, with optimal
peak $T$.

Conversely, let $q$ be any matching pair response. It is quadratic, so
its parity totals agree. Write $q=a+x+y$, where $x,y\ge0$ are its
increments on $P$ and $P^c$. Parity balance says
\[
 \sum_{P}x=D+\sum_{P^c}y\ge D.
\]
Choose $0\le x'\le x$ with total $D$ and put $q'=a+x'$.
Then $a\le q'\le q$, so \eqref{eq:intermediate} preserves all
observations and does not increase the peak. The preceding headroom
argument gives nonnegative pair factors for $q'$. Hence it is complete
to allocate just $D$ on $P$.

The actual positive support of such an allocation is admissible by the
tight-witness condition. Conversely any allocation supported inside an
admissible $U$ matches. For $C\ge T$, total increment $D$ fits on $U$
under peak $C$ precisely when
\begin{equation}\label{eq:capacity}
 \sum_{b\in U}(C-a_b)\ge D.
\end{equation}
Necessity is summation; sufficiency follows by filling the nonnegative
capacities greedily. This gives \eqref{eq:C3}.

For nonemptiness, some maximum-floor vertex $r$ lies in $P$: a maximum
on the other parity has a neighbour of at least equal value. The singleton
$\{r\}$ is admissible. Indeed, if $r$ is tight for a proper context,
flip an omitted coordinate. The resulting neighbour $w$ has the same
context value. Tightness and $a_w\le a_r=T$ force $a_w=T$ and $w$ tight
as well. Thus $S_H$ cannot be the singleton $\{r\}$.

For an admissible $U$, let $K_U$ be the maximum of $T$ and the rounded
value in \eqref{eq:grid}. The capacities $K_U-a_b$, $b\in U$, are
nonnegative multiples of $h$ whose sum is at least $D$. Since $D$ is also
a multiple of $h$, greedy filling gives a grid allocation of total $D$;
Lemma~\ref{lem:cube} then gives grid factors. Conversely, a matching grid
response has a peak $\Pi\in h\mathbb Z$. The preceding reduction gives
an admissible support $U'$ with
$\sum_{b\in U'}(\Pi-a_b)\ge D$. Hence $\Pi\ge T$ and
$\Pi\ge h\ceil{(D+\sum_{b\in U'}a_b)/(|U'|h)}$, proving the reverse
inequality.
\end{proof}

\section{The decision and construction procedure}\label{sec:procedure}
\begin{corollary}[Complete boundary-only procedure]\label{cor:procedure}
Given the twelve consistent anchors of the bounded menu, compute the
floor by \eqref{eq:flooranchors}. Compute $C_0,C_1$ by
Proposition~\ref{prop:blocks}, $C_2$ by Theorem~\ref{thm:path}, and
$C_3$ by Theorem~\ref{thm:triangle}. Then
\[
 C_3\le C_2\le C_1\le C_0.
\]
For a finite real cap $C$, the least feasible number of genuine scopes is
$\min\{p:C_p\le C\}$. If the set is empty, no permitted replacement
has peak at most $C$; this happens exactly when $C<C_3$. Every finite threshold is attained. The same procedure handles
a common factor grid, changing only the three-pair rounding formula.
\end{corollary}
\begin{proof}
The preceding results give necessity, sufficiency and attainment for
each budget. The feasible classes are nested, giving the inequalities.
For construction, use the canonical block tables, a retained path table
and its row--column factorization, or a minimizing support with a
capacity allocation followed by cube flow. Count the genuinely nonzero
mixed differences of the resulting pair tables. A vanishing difference
can only lower the achieved budget.
\end{proof}

For the uncapped problem the answer is $\min\{p:C_p<+\infty\}$;
an infinite threshold denotes an infeasible budget. Since every matching
response dominates the floor, $C_p\ge T$ for all $p$. Theorem~\ref{thm:triangle}
gives $C_3<+\infty$, so the uncapped minimum always exists and is at most three.
The common-grid conclusion assumes both the outputs and all context cells
lie on that grid, as in the path and triangle theorems.
This is a finite certificate procedure, not a claim about a numerical
black-box optimizer. After the anchors, its search consists of constant
size block tests, at most twelve eight-cell path tables, and at most
fifteen subsets of four cells. The flow has eight cube vertices and
twelve edges. Input bit lengths still affect arithmetic cost.
For this bounded integer-strength menu, the common-context grid condition
is equivalent to $h=1/k$ for a positive integer $k$, since a context cell
of value $1$ occurs. The observations must also lie on that grid.
For a general proper-context family the path and triangle theorems
remain valid with its full supplied profile. The block formulas and the
twelve-query compression above have been stated for the bounded menu.

\section{Examples and essential boundaries}\label{sec:examples}
\subsection{OR: pair count, peak and a grid penalty}
For the running OR example every pair anchor is $(0,1,1,1)$ and $m=0$.
Its compatible floor is $F$ itself. Every matching response therefore
satisfies $Q(000)=0$ and $Q(b)\ge1$ elsewhere. These necessary
inequalities give the lower bounds below. For each displayed construction,
matching for these unit-strength probes follows by using $000$ when at
most one favoured bit is $1$
and $111$, where its value is $1$, for probes favouring two $1$s.
The block identities fail for every possible isolated coordinate, so
$C_0=C_1=\infty$.

The even parity is deficient by $D=1$. The support
$U=\{011,101,110\}$ is admissible: the unit-strength witnesses $000$
and $111$ just described lie outside it. Distributing $D$ equally over
$U$ raises each of its cells by $1/3$. A quadratic response has equal
parity totals. Its four odd cells sum to at least $4$, while $Q(000)=0$;
its three remaining even cells must therefore have maximum at least $4/3$.
The table
\begin{equation}\label{eq:ORtriangle}
 Q_\triangle(a,b,c)=a+b+c-\tfrac23(ab+ac+bc)
\end{equation}
attains this bound. In lexicographic order it is
$(0,1,1,4/3,1,4/3,4/3,1)$.
It is a sum of three nonnegative tables on the cyclic ordered scopes
$(a,b),(b,c),(c,a)$, each with cells
\[
 (\phi_{00},\phi_{01},\phi_{10},\phi_{11})=(0,1/3,2/3,1/3).
\]
This also exhibits attainment on the one-third grid.

If a pair $ij$ is missing, its face with the third bit zero is balanced.
The two singleton values are at least $1$ and the origin is zero, forcing
the doubleton value to be at least $2$. The nonnegative path
\begin{equation}\label{eq:ORpath}
 Q_{\mathrm{path}}(a,b,c)=(1-a)b+a(1-c)+c
\end{equation}
has peak $2$ and matches, proving \eqref{eq:or-summary}.
For $h=1/k$, $k\in\mathbb N$, the three-pair threshold is
$\ceil{4k/3}/k$ by \eqref{eq:grid}; integer factors require peak $2$.

For comparison only, allowing a hidden bit gives the exact response
\begin{equation}\label{eq:ORhidden}
 F(a,b,c)=\min_{z\in\{0,1\}}\{z+(a+b+c)(1-z)\},
\end{equation}
with three genuine pair scopes and response peak $1$. This illustrates the effect
of the no-hidden restriction; it is not a general hidden-network frontier.

\subsection{A profile that needs three pair scopes}
For $L=1$, the source $F(b)=\mathbf1[\wt(b)\ge2]$ has every pair
anchor equal to $(0,0,0,1)$ and is its own compatible floor. Every
matching response has all three singleton values zero: a zero observation
favouring $10$ on a pair must be attained there, and the other state in
that pair cell is a doubleton with floor value $1$. If pair $ij$ is
missing, balance on the third-bit zero face would give
$q_{000}+q_{\text{doubleton}}=0$, contradicting nonnegativity and that
doubleton's floor value. Thus $C_2=\infty$. Parity balance forces $q_{111}\ge3$,
and $q=ab+ac+bc$ matches with peak $3$. Hence $C_3=3$.

\subsection{Finite observations versus full min-marginals}
For $L=1$, let $F_2=\min(2,a+b+c)$, whose table is
$(0,1,1,2,1,2,2,2)$. Its pair anchors are $(0,1,1,2)$.
The floor is $(0,1,1,2,1,2,2,2)$, with deficient odd parity, $D=1$ and
$T=2$. The matching path
\[
 Q_2=2a+(b+c)(1-a)=(0,1,1,2,2,2,2,2)
\]
has peak $2$, and the canonical unary table $a+b+c$ has peak $3$.
The formulas give $(C_0,C_1,C_2,C_3)=(3,3,2,2)$.

Now require all actual pair min-marginals of $F_2$, rather than the
bounded observations. Here a pair min-marginal is
$\mu_I(u)=\min_{b:b_I=u}F_2(b)$.
They are still $(0,1,1,2)$, but impose different constraints on a
competitor. Its doubleton values are at least $2$ from the margin-two
fibres. A margin-one fibre contains a singleton and a doubleton, so
attainment fixes the singleton at $1$. A margin-zero fibre contains
the origin and a singleton already fixed at $1$, so it fixes the origin
at $0$. Equal parity totals then give
$q_{111}=\sum_{\wt(b)=2}q_b-3\ge3$.
The unary table attains peak $3$. Thus the full-margin threshold is $3$
although the finite-observation threshold is $2$.

\subsection{The equality endpoint does not pin competitor margins}
Even when $L=\max F-\min F$, the source anchors can be its actual
pair min-marginals without forcing those margins on every matching
competitor. For the OR source at $L=1$ take
\[
 Q_{\mathrm{bad}}=2(a+b+c)-\tfrac53(ab+ac+bc).
\]
Its values at weights $0,1,2,3$ are $0,2,7/3,1$. It has a nonnegative
pair realization: on the same cyclic ordered scopes use
$(0,1,1,1/3)$. At these unit strengths the observations match OR, using $000$ for probes
with at most one favoured $1$, and $111$ for two favoured $1$s. But
its actual pair margin at $01$ is $2$, whereas OR has margin $1$.
It fails the strength-two profile. Therefore source-envelope recovery
at the equality endpoint is not competitor-margin recovery.

\subsection{Why contexts must omit a coordinate}
The capped path theorem fails for unrestricted full-state contexts.
Take $q=\tfrac12(a+b)(1-c)+c$, a nonnegative two-scope path with peak
$1$, and contexts $0$ and $H_v(b)=\mathbf1[b\ne v]$ for
$v=011,101,110$. The outputs are $0,1,1,1$; the floor is $1$ on
these three doubletons and $0$ elsewhere. For every hub, the hub-one
face has off-diagonal values $1,1$ and diagonal values $0,0$.
Every concentrated path candidate therefore raises a cell to $2$.
A cap-one path exists, but no candidate has that cap. These contexts
depend on all three coordinates and lack the neighbour property used
in Theorem~\ref{thm:path}. Theorem~\ref{thm:triangle} also uses properness
to obtain antipodal headroom; no full-state extension of either cap
theorem is asserted. The support gives an improper-context example where
the triangle formula is finite although no matching pair response exists.

\section{Sharp caps for Boolean-network sources}\label{sec:sharp-cap}
We now add a source assumption, while keeping the replacement
boundary-only. A \emph{Boolean pair-network source} is a response
$F(b)=\min_z\sum_j\psi_j(b,z)$ of finitely many Boolean hidden variables
and finite nonnegative factors of arity at most two. Its graph has all
boundary and hidden variables as vertices, with an edge for each pair
scope; width means ordinary treewidth of this graph. No input width
bound is assumed. Write $M=\max F$. The bounds concern the total
response peak, rather than an individual primitive cell.

For a cube edge $e=\{v,w\}$ put $m_e=\min(F_v,F_w)$. These twelve values
are the full pair min-marginals and determine all smaller min-marginals.
Let $C_{\rm full}(F)$ be the infimum of the peaks of nonnegative replacements
\eqref{eq:rep} preserving every $m_e$, and let $C_{{\rm full},h}(F)$
also require factor cells in $h\mathbb Z$, $h>0$.
The floor $a$ in this section is the full-margin floor below; it may
differ from the floor of a prescribed bounded menu. For a proper menu
$\mathcal H$, let $C_{3,h}(\mathcal H)$ denote the analogous infimum over
matching replacements \eqref{eq:rep} whose factor cells lie in
$h\mathbb Z$; no grid condition is imposed on the context cells.
Theorem~\ref{thm:network-cap} bounds this quantity by full-margin transfer,
without applying the finite-profile grid formula to off-grid contexts.

\begin{proposition}[Full-margin specialization]\label{prop:full-cap}
For any finite nonnegative $F$, set
\[
 a_v=\max_{w\sim v}m_{vw},\qquad T=\max a,
 \qquad R=\{v\in P:a_v\ge a_w\text{ for all }w\sim v\},
\]
where $P$ is a deficient parity and $D$ its deficit as in
\eqref{eq:deficit}, applied to this full-margin floor $a$. If $D=0$,
$C_{\rm full}=T$. If $D>0$, $R$ is
nonempty and, with $\rho=|R|$,
\begin{equation}\label{eq:full-cap}
 C_{\rm full}=\max\left\{T,\frac{D+\sum_{v\in R}a_v}{\rho}\right\}.
\end{equation}
If every $m_e\in h\mathbb Z$, the grid optimum replaces the average by
$h\ceil{(D+\sum_Ra_v)/(\rho h)}$. Both optima are attained.
\end{proposition}
\begin{proof}
Choose a finite strength $K>M$ and take $0$ and the twelve pair-favoured
contexts of that strength. Their outputs are $m_e$. Every matching
nonnegative response must attain each such output in its favoured edge,
since a mismatch costs at least $K>m_e$. Thus this finite family is
equivalent to full-margin matching. Its compatible floor is the stated
$a$: unfavoured terms $m_e-H$ are negative and cannot affect the floor.

On every edge $\{v,w\}$, the bounds $m_e\le a\le F$ give
$\min(a_v,a_w)=m_e$. With unequal floor values, the tight set is its lower
endpoint; on a tied edge it contains both endpoints. Hence a support
$U\subseteq P$ is admissible exactly when $U\subseteq R$. The context
$0$ adds no restriction: a minimum-floor vertex in $R$ has a
minimum-floor neighbour on the opposite parity. A maximum-floor vertex
exists in each parity by Lemma~\ref{lem:floor}, so $R\ne\varnothing$.
Adding any vertex to a support cannot raise its
optimal cap: at any cap at least $T$ it only adds nonnegative allocation
capacity. Theorem~\ref{thm:triangle} therefore minimizes at $U=R$,
giving \eqref{eq:full-cap} and attainment. For grid margins choose
$K\in h\mathbb Z$ with $K>M$ and apply its grid conclusion.
\end{proof}

The strict strength inequality in this proof is essential to its
pinning argument. It does not identify all bounded observations at
$L=M$ with full-margin constraints; Section~\ref{sec:examples} already
gave an equality-endpoint counterexample.

\begin{proposition}[Equality at three times the source peak]\label{prop:cap-equality}
For every finite nonnegative $F$ with $M=\max F>0$,
$C_{\rm full}(F)\le3M$. Equality holds exactly when, after permuting
and/or complementing the coordinates, its lexicographic table is
\begin{equation}\label{eq:cap-equality-shape}
 F=(s,0,0,M,t,M,M,M),\qquad 0\le t<M,\quad t\le s\le M.
\end{equation}
\end{proposition}
\begin{proof}
Cube symmetries preserve $C_{\rm full}$ by reindexing the nonnegative
pair tables and their margins. If $D=0$, the cap is $T\le M$.
Otherwise choose a global floor maximum
$r\in P$. Its antipode has neighbours $P\setminus\{r\}$, so the
neighbour property gives
\[
 a_{\bar r}\le\max_{P\setminus\{r\}}a
       \le\sum_{P\setminus\{r\}}a.
\]
Consequently
\[
 D=\sum_{w\sim r}a_w-T+a_{\bar r}
                 -\sum_{P\setminus\{r\}}a
 \le\sum_{w\sim r}a_w-T\le2T.
\]
Equation~\eqref{eq:full-cap} yields
$C_{\rm full}\le T+2T/\rho\le3M$. If $\rho\ge2$, this is at most
$2T\le2M<3M$. Equality therefore forces $T=M$, $\rho=1$ and
$D=2M$. All three neighbours of $r$ then have floor $M$, and
$a_{\bar r}=\max_{P\setminus\{r\}}a=\sum_{P\setminus\{r\}}a$.
At most one of those three values is positive; call it $t$. It is less
than $M$, or there would be a second eligible maximum. Cube symmetries
put $r$ at $111$ and that optional positive vertex at $100$. The floor
is $(t,0,0,M,t,M,M,M)$.

Since $a\le F\le M$, its four $M$ rows are fixed. Edges to these rows
force $F_{001}=F_{010}=0$ and $F_{100}=t$. Only $F_{000}=s$ is free,
with $t\le s\le M$, proving necessity. Conversely,
\eqref{eq:cap-equality-shape} has that floor, deficit $2M$ and sole
eligible deficient vertex $111$. Its cap is $3M$ by
\eqref{eq:full-cap}; an explicit nonnegative triangle is
\[
 Q=t(1-b)(1-c)+M(ab+ac+bc).
\]
It preserves every edge minimum. At the excluded endpoint $t=M$ a
second eligible maximum appears and the optimum is $2M$.
\end{proof}

\begin{lemma}[Quantitative majority preservation]\label{lem:network-parity}
Let $E,O$ be the even and odd boundary classes. Every Boolean pair-network
source satisfies
\begin{equation}\label{eq:network-parity}
 \sum_{v\in E}F_v\le2\sum_{v\in O}F_v,
 \qquad \sum_{v\in O}F_v\le2\sum_{v\in E}F_v.
\end{equation}
\end{lemma}
\begin{proof}
Take four tuples on a two-bit square and form the majority of each
three-element subcollection. A cell occurring $n$ times among the
inputs occurs at most $2n$ times among the four outputs. If $n=0$,
binary majority cannot create that cell: it equals an input tuple of
its triple. If $n\ge2$, four outputs suffice for the bound. If $n=1$,
complement the coordinates to send its unique occurrence to $00$;
complementation commutes with majority and preserves these multiplicities.
An output $00$ must contain it and an $01/10$ pair among the other
three inputs; there are at most two such pairs. Repeated tuples are
allowed. Nonnegative cell weights give the cost inequality. A unary
cell occurring once is never a majority output; if it occurs at least
twice, the four outputs suffice for the bound. For a nullary cell the
input and output counts are both four, so the bound holds as well.

Choose optimal full assignments at $001,010,100,111$. The four
coordinatewise triple majorities have the four even boundary rows,
once each. Apply the same majority to every network variable, sum
the local inequalities and bound each resulting energy below by its
boundary response. This gives the first inequality; starting from the
even rows gives the second. All chosen minima are attained.
\end{proof}

Binary-majority conservativity is classical
\cite[Proposition~19]{CJZ}. The same count and optimal-witness majority
argument appear for binary-clause violation costs in the majority
coefficient paper \cite[Section~6]{BarritzMajority}: the four triple
majorities of optimal odd contacts give the four even boundaries, and
each clause is falsified at most twice as often. Decomposing nonnegative
pair and unary tables into cell indicators gives \eqref{eq:network-parity}.
This is a factor-two cost inequality, not a factor-one fractional
polymorphism or a new approximation algorithm.

\begin{theorem}[Strict cap, sharp supremum and grid bound]\label{thm:network-cap}
Every Boolean pair-network source with $M=\max F>0$ has
\begin{equation}\label{eq:strict-network-cap}
 C_{\rm full}(F)<3M.
\end{equation}
The supremum of $C_{\rm full}(F)/M$ is nevertheless $3$, already over
sources of width at most two. If every effective value $F_v\in h\mathbb Z$,
then a grid replacement exists and
\begin{equation}\label{eq:network-grid}
 C_{{\rm full},h}(F)\le3M-h.
\end{equation}
No grid condition is imposed on the source's primitive cells.
For every $M>0$ and $h>0$ with $M/h\in\mathbb Z_{\ge1}$, some source
of width at most two attains $3M-h$. Both upper bounds transfer to every
proper-context observation menu; in particular
$C_{3,h}(\mathcal H)\le3M-h$ for the profile of such a grid-valued $F$. For the bounded menu at each fixed integer $L=M$,
the real supremum remains $3$, and the grid bound is attained for every
$h=L/n$, $n\in\mathbb Z_{\ge1}$. Here $h$ is a factor grid; the context
cells need not lie on it.
\end{theorem}
\begin{proof}
Permuting or complementing boundary coordinates preserves the network
source class, and preserves or swaps the two parity classes. Thus
\eqref{eq:network-parity}, which includes both inequalities, applies to
the normalized shape of Proposition~\ref{prop:cap-equality}. It would have
parity sums $3M+s$ and $M+t$. Equation~\eqref{eq:network-parity} would
require $M\le2t-s\le t<M$, a contradiction. The already attained
optimum is therefore strictly below $3M$.

For grid data the margins, floor, $T,D$ and $M$ lie in $h\mathbb Z$,
with $M\ge h$. If $D=0$, cap $T$ suffices. If $D>0$ and $\rho=1$, the
sole eligible vertex is a global maximum; its real cap is $T+D$,
already on the grid. Strictness gives $T+D\le3M-h$. If $\rho\ge2$,
the support average in \eqref{eq:full-cap} is at most
$T+2T/\rho\le2T\le2M$. Its grid ceiling still cannot exceed $2M$,
so Proposition~\ref{prop:full-cap} gives
$C_{{\rm full},h}\le2M\le3M-h$. This avoids rounding an arbitrary
strict real inequality up to $3M$.

Equal proper min-marginals preserve $\min(F+H)$ for every
proper $H$, by minimizing over omitted coordinates first. The grid
construction therefore transfers without requiring probe strengths
or their outputs to share the source grid.

For sharpness take $0<\nu<M$ and two independent hidden bits:
\begin{align*}
 \mathcal E={}&\nu[(1-a)z+b(1-z)+c(1-z)]\\
             &+M[aw+b(1-w)+(1-c)(1-w)].
\end{align*}
Its nonnegative pair factors have graph $K_{2,3}$, of ordinary width
two: join the bags $\{a,z,w\}$, $\{b,z,w\}$, $\{c,z,w\}$ in a path.
Its response is
\[
 F_\nu=(0,\nu,\nu,\nu,M,0,M,M).
\]
The pair min-marginals, in order $00,01,10,11$, are
$ab:(0,\nu,0,M)$, $ac:(0,\nu,M,0)$ and $bc:(0,0,\nu,\nu)$.
The nonnegative triangle
\begin{equation}\label{eq:sharp-cap-tables}
 \phi_{ab}=(0,0,0,M),\quad
 \phi_{ac}=(0,\nu,M,0),\quad
 \phi_{bc}=(0,0,\nu,0)
\end{equation}
equals $F_\nu$ except at $110$, whose value becomes $2M+\nu$.
All edge minima are unchanged. The floor is $F_\nu$, with deficit
$M+\nu$ and sole eligible deficient vertex $110$, so this cap is
optimal by \eqref{eq:full-cap}.

For bounded observations fix $M=L\in\mathbb Z_{\ge1}$. An output
less than $L$ for a strength-$L$ favoured pair must be attained in
that edge; every favoured row is at least its output in any case.
The favoured cells $ac=01$, $ab=11$ and $ac=10$ give
$Q_{001}\ge\nu$ and $Q_{100},Q_{110},Q_{111}\ge M$. Then $ab=00$
and $ac=11$ force $Q_{000}=Q_{101}=0$. Since
$Q_{110},Q_{111}\ge M>\nu$, the cells $bc=10,11$ force
$Q_{010}=Q_{011}=\nu$. The full quadratic parity identity is
\[
 Q_{000}+Q_{011}+Q_{101}+Q_{110}
 =Q_{001}+Q_{010}+Q_{100}+Q_{111}.
\]
Substitution gives $Q_{110}=Q_{001}+Q_{100}+Q_{111}\ge2M+\nu$.
Thus \eqref{eq:sharp-cap-tables} is optimal even for the bounded menu.
Rational $\nu\uparrow M$ proves the sharp supremum. At $\nu=M$
another eligible maximum appears and the optimum drops to $2M$;
this endpoint is not a factor-three attainer.

For $n=M/h\ge2$, take $\nu=M-h$. The displayed factors lie in
$h\mathbb Z$ and attain $3M-h$. If $n=1$, use
$F=M\operatorname{OR}_3$, realized by the nonnegative Boolean star
$\min_z[Mz+M\sum_i b_i(1-z)]$. The grid path
$M[(1-a)b+a(1-c)+c]$ has peak $2M=3M-h$ and preserves all full
pair margins. At $L=M$, a matching grid response of smaller peak
would take only values $0,M$. The three strength-$M$ unary probes
favouring $1$ force every nonzero input row to $M$, and $H=0$ forces
$000$ to zero. It would equal $M\operatorname{OR}_3$, whose nonzero
cubic coefficient excludes a boundary pair sum. This proves grid
sharpness for the bounded menu. The same lower bound applies to
full-margin matching, since it preserves every proper observation.

\end{proof}

\paragraph{Scope and antecedents.}
The two-hidden architecture is classical tropical restricted-Boltzmann
geometry \cite[Section~2, Eq.~(4)]{CMS}; its additive normalization must
be restored for absolute costs. Raising one configuration to cancel a
cubic is explicit in Ishikawa \cite[Sections~3.1 and~3.3]{Ishikawa}:
here the triangle response is $F_\nu+(M+\nu)ab(1-c)$. Preservation of
all proper margins, the equality analysis and the optimized peak are
proved separately above. Historical novelty remains unresolved.

The source hypotheses matter. Signed primitive factors realize majority
as $\min_z[ab+ac+bc+4z-2z(a+b+c)]$; a nonnegative four-state hidden
star realizes it as $\min(1,a+b,a+c,b+c)$. This source has peak $1$
and full-margin cap $3$, so neither convention can replace the stated
one. Nor may a positive source baseline simply be subtracted. For
$\operatorname{Maj}(a,b,c)=\mathbf1[a+b+c\ge2]$, the response
\[
 G=2+\operatorname{Maj}
 =\min_z\{ab+ac+bc+2(1-z)+2z[(1-a)+(1-b)+(1-c)]\}
\]
is a nonnegative Boolean pair-network source with $M=3$. Its floor
is $G$, with $D=2$ and $R=\{111\}$, so \eqref{eq:full-cap} gives
$C_{\rm full}(G)=5$, attained by $2+ab+ac+bc$. Subtracting two
produces majority, which violates \eqref{eq:network-parity} and has
cap $3$ at peak $1$. The strict bound uses the absolute peak of the
source as given. Constant-closed expressive power
\cite[Section~3]{CJZ} is broader than the exact absolute projection.
The grid claim is a
full-margin construction; it does not weaken the hypotheses of the
general finite-profile grid formula. The source bound $M$ and its
network origin are assumptions, not information recovered by the
twelve observations.

\section{Scope, further extensions, and assurance}\label{sec:assurance}
\paragraph{Scope and further directions.}
The results concern exact, consistent observations on three bits and
nonnegative replacements without hidden variables, under the stated context
hypotheses. The network-source bounds preserve full proper min-marginals
and hence the bounded observations, without reconstructing the source.
They do not classify general capped hidden-network frontiers, larger boundaries
or noisy observations. Extending cap-preserving concentration to larger
observation families is open here. Historical novelty remains unresolved.

\paragraph{Research standard, status and verification.}
The principal results are candidates under AIM-R v2.6 Accepted~\cite{AIMR},
supported by written arguments, adversarial AI review and exact example
checks. The general completeness proofs are not mechanically verified or
formalized. Fresh-context AI exposition assessments cover the original
core and the sharp-cap addition at the editions identified in the report.
The report records affected-change checks and assessment limitations.

\paragraph{AI assistance and actual human assessment.}
GPT systems assisted with derivations, source assessment, code and writing.
Claude (Anthropic) and ChatGPT (OpenAI) provided adversarial AI review
of earlier drafts. Claude reviewed the sharp-cap addition, and ChatGPT
audited its exposition; the report identifies their scopes and limits. Robert Barritz directed the work and retains release
and correction responsibility. No expert human review is recorded; the
extent of other human mathematical examination is unspecified.

\paragraph{Tools and computational resources.}
Python's standard-library rational arithmetic checks the examples, anchor
recovery, factors and rejection controls. Additional exact checks cover
local majority counts, cap constructions and sharpness controls. These do not prove
the general theorems. Replay needs no solver, accelerator, network or
external AI service. \LaTeX\ produces the article. Software versions and
check scope are in the report; no performance result is claimed.

\paragraph{Reproducibility and supporting material.}
The support archive is \texttt{observation-cap-support-\allowbreak v3.zip}.
Its \texttt{README.txt} gives the entry points to the source,
\texttt{CLAIMS.tsv}, example replay and expected output. The
\emph{Verification and Reproducibility Report} for Version~3
(\texttt{VERIFICATION.md}), separates retained component coverage from
this manuscript's current gaps. The article's proofs are the decisive route.

\paragraph{Reuse and declarations.}
Original text and code are offered under CC0~1.0; cited third-party work
retains its own rights. The author declares no funding and no competing
interests.

\paragraph{Corrections.}
Reports may be sent to \url{https://tally.so/r/XxVr7O}, identifying the
edition and the affected statement. Released editions will be preserved
and substantive corrections linked to the editions they affect, following
the AIM-R correction process.

\appendix
\section{A sharp deterministic query count}\label{sec:queries}
\begin{proposition}\label{prop:queries}
For this bounded menu, twelve observations suffice to determine the
least number of genuine pair scopes without a response cap. Every exact
deterministic algorithm using only menu queries needs twelve in the
worst case, even if it is adaptive.
\end{proposition}
\begin{proof}
Sufficiency follows from Proposition~\ref{prop:anchors} and
Corollary~\ref{cor:procedure} together with the uncapped rule in
Section~\ref{sec:procedure}. For necessity compare $F_0=0$ with the
twelve tables $F_e=\mathbf1_e$, one for each cube edge $e$.
Each $F_e$ is a single nonnegative genuine pair table; its favoured anchor has $e_{ij}(x,y)=1$ while
$e_i(x)=e_j(y)=m=0$, so condition $Z$ fails. Its only nonzero observations
are pair probes whose favoured pair cell is precisely $e$; all strengths
on that cell give output $1$. Every other query gives $0$, as do all
queries on $F_0$.

Follow an algorithm's all-zero transcript. A query can test at most one
of the twelve edge categories. If one category remains unqueried,
$F_0$ and its $F_e$ give the same transcript but require different
answers, zero versus one scope. All twelve categories are necessary.
This is the usual all-zero adversary for deterministic OR queries;
no randomized or noisy-query lower bound is asserted.
\end{proof}

\end{document}